\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=25mm,headheight=14pt]{geometry}
\usepackage{xcolor,booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{ink}{gray}{0.08}
\definecolor{mist}{gray}{0.89}
\definecolor{faint}{gray}{0.97}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\tikzset{
  chart/.style={font=\small,>=Stealth,line width=.55pt},
  block/.style={draw=ink,fill=mist,minimum height=7.3mm,align=center,inner sep=3pt},
  probe/.style={draw=black!75,dashed,fill=white,minimum height=7.3mm,align=center,inner sep=3pt},
  plate/.style={draw=black!75,fill=faint,minimum height=7.3mm,align=center,inner sep=3pt},
  flowarrow/.style={->,draw=ink,line width=.75pt},
  mute/.style={font=\small\sffamily,text=black!85}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\RR}{\mathbb R}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\smallhead}[1]{\smallskip\noindent\textbf{#1.}\enspace}

\allowdisplaybreaks[1]
\newcommand{\PaperTitle}{Maximizing the Minimum Absolute Derivative at the Roots of a Polynomial}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries\fontsize{16}{20}\selectfont
  Maximizing the Minimum Absolute Derivative\\at the Roots of a Polynomial}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace 28 December 2026}

\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
Among monic polynomials of degree $k\ge2$ with all roots real
and their squares summing to one, we maximize the least absolute derivative at a root.
There is a unique maximizing polynomial. Its roots are simple and
symmetric about zero. For odd $k$ they are scaled Chebyshev extrema.
For even $k\ge4$ the interior roots come from two reflected Jacobi
polynomials with a parameter fixed by one vanishing integral.
We compute the optimum without locating the interior roots. For $k\ge3$ the ratio of the
absolute derivative at any interior root to that at either outermost root
is $1/2$ for odd $k$ and $a_{k-1}<1/2$ for even $k$.
As $k$ tends to infinity through even integers,
$(k-1)^3(1/2-a_{k-1})\to8/\pi^2$.
\end{abstract}

\section{A derivative bound at every root}\label{sec:intro}

Let $\omega_y(X)=\prod_{j=0}^{k-1}(X-y_j)$, with real roots listed
with multiplicity. If $\sum_j y_j^2=1$, how large can we make
the smallest of $|\omega_y'(y_0)|,\ldots,|\omega_y'(y_{k-1})|$?
The normalization fixes scale but leaves the center of the roots
free. For simple roots this amounts to minimizing the largest
absolute value of the unscaled barycentric weights $1/\omega_y'(y_j)$.

\smallhead{Extremal roots}
Schur's discriminant problem, as stated by Popoviciu
\cite[Theorem~XIII, p.~84]{pop}, also bounds the sum of squares of
the roots by one. It maximizes the discriminant and leads to scaled
Hermite zeros. We maximize the \emph{least} absolute derivative at
a root. For divided differences on an interval, Rogers
\cite[Theorem~3]{rogers} minimizes the sum of the absolute reciprocal
derivatives. Section~\ref{sec:odd} compares the resulting grids.

Our motivation comes from approximation by sums of products.
There, reciprocal derivative magnitudes describe the limiting fractions of
a coefficient bound used by the terms \cite{symmetry}. Here all
parameters concern the roots alone.

\smallhead{A change of scale}
For any real tuple put $D_j(y)=\prod_{\ell\ne j}(y_j-y_\ell)$
and define
\begin{equation}\label{eq:nodes}
 V_k=\min\left\{\sum_j y_j^2\,\middle|\,
 y_0>\cdots>y_{k-1},\quad \sum_j y_j=0,\quad
 |D_j(y)|\ge1\ \text{for all }j\right\}.
\end{equation}
The barycentric weights $1/D_j$ are the leading coefficients
of the Lagrange basis polynomials. Their magnitudes are $1/|D_j|$.

The ordered minimizer $y^*$ exists and is unique
(Lemma~\ref{lem:nodes}). We show that it gives the entire set
of maximizers for the original question.

\begin{theorem}[Least nodal derivative]\label{thm:extremal}
Let $k\ge2$ and $\omega_y(X)=\prod_{j=0}^{k-1}(X-y_j)$ for
$y\in\RR^k$. Then
\[
 \max_{\sum_j y_j^2=1}\min_j|\omega_y'(y_j)|
       =(\sqrt{V_k})^{-(k-1)}.
\]
All maximizers are permutations of $y^*/\sqrt{V_k}$. In particular,
every maximizer is centered. To obtain the maximizing nodes,
normalize the pair $(1,-1)$ for $k=2$, the Chebyshev extrema in
Theorem~\ref{thm:odd} for odd $k\ge3$, or the endpoints $\pm1$ together
with the zeros of the two Jacobi factors in Theorem~\ref{thm:even}
for even $k\ge4$.
\end{theorem}

For example, the four optimal roots are proportional to
$\sqrt5,1,-1,-\sqrt5$. The two inner roots have the least
absolute derivative. The ratio of this derivative magnitude
to that at either endpoint is $1/\sqrt5$. Figure~\ref{fig:nodes}
compares the weight magnitudes for four and five nodes.

\smallhead{How to construct the polynomial}
Section~\ref{sec:nodes} proves the scale change. The main issue
then is how to certify a candidate on which all interior constraints
are tight. Section~\ref{sec:odd} represents the multipliers by an
interpolation polynomial. For odd $k$ this works on the Chebyshev
grid. For even $k\ge4$, Section~\ref{sec:even} constructs the
reflected pair of Jacobi factors, and Section~\ref{sec:balance}
uses a zero integral to produce the required signs. Finally
Section~\ref{sec:values} gives an equation in one variable and the
asymptotics of the endpoint ratio.

\section{The interpolation problem}\label{sec:nodes}

\begin{lemma}[Centered nodes]\label{lem:nodes}
For $k\ge2$ the feasible set in \eqref{eq:nodes} is nonempty, closed and convex.
There is a unique optimizer $y^*$, with $y^*_j=-y^*_{k-1-j}$ and
$V_k>0$. Without the ordering constraint the optimizers are exactly
its permutations.
\end{lemma}
\begin{proof}
Subtract the indices $0,\ldots,k-1$ from their mean. The resulting
nodes are centered and all pairwise distances are at least one.
The inequalities $|D_j|\ge1$ exclude collisions, so replacing strict
order by weak order gives the same closed set. The sublevel of the
sum of squares determined by this test point is compact after
intersection with the feasible set. On the ordered chamber every
$|y_i-y_j|$ with $i\ne j$ is positive affine. Thus $\log|D_i|$ is
concave and its nonnegative superlevel set is convex. The objective
is strictly convex, so the minimizer is unique. Reflection followed
by reversal preserves feasibility and the objective, giving the stated
symmetry. Distinctness implies positivity. Sorting any unordered
tuple preserves the objective and permutes the constraints.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:extremal}]
Differentiating the product gives $\omega_y'(y_j)=D_j(y)$ even
with coincident nodes, which make the minimum zero. At $y^*$ some
$|D_j|=1$, since otherwise a small contraction of the tuple would
preserve feasibility and improve the objective.

Let $r=\sqrt{V_k}$. If a unit tuple $y$ has minimum at least
$r^{-(k-1)}$, then $z=ry$ satisfies all derivative bounds in
\eqref{eq:nodes} and has squared norm $V_k$. Subtracting its mean
$m$ preserves all differences and reduces the squared norm to
$V_k-km^2$. Lemma~\ref{lem:nodes} forces $m=0$ and identifies $z$
up to permutation. Conversely each permutation of $y^*/r$ has unit
norm and attains the proposed value by the tight constraint.
The explicit forms follow from Proposition~\ref{prop:small} and
Theorems~\ref{thm:odd} and~\ref{thm:even}.
\end{proof}

\begin{proposition}[Small degrees]\label{prop:small}
The table gives the minimizing tuples $y^*$ and values $V_k$ for
\eqref{eq:nodes}. Divide each tuple by $\sqrt{V_k}$ to obtain the
unit-norm roots in Theorem~\ref{thm:extremal}.
\[
\begin{array}{ccl}
 k & V_k & y^*\\ \hline
 2 & 1/2 & (1/2,-1/2)\\
 3 & 2 & (1,0,-1)\\
 4 & 3 & (\sqrt5/2,1/2,-1/2,-\sqrt5/2).
\end{array}
\]
\end{proposition}
\begin{proof}
The displayed nodes are feasible by substitution. For $k=2$ the
squared distance is at most twice the sum of squares. For $k=3$
the middle constraint on the symmetric optimizer $(b,0,-b)$ gives
$b^2\ge1$. For $k=4$ write the optimizer as $(b,a,-a,-b)$ with
$0<a<b$. The constraint at $a$ gives $2a(b^2-a^2)\ge1$. Hence
\[
 a(2a^2+2b^2-3)
 =[2a(b^2-a^2)-1]+(2a-1)^2(a+1)\ge0.
\]
This gives the stated lower bounds and uniqueness finishes the proof.
\end{proof}

\section{The Chebyshev bound and its equality cases}\label{sec:odd}

On $[-1,1]$, Rogers \cite[Theorem~3]{rogers} shows that the
Chebyshev extrema uniquely minimize the operator norm
$\sum_j |D_j|^{-1}$ of the divided difference. Their endpoint
weights have half the magnitude of
the interior weights \cite[(5.4)]{bary}. In \eqref{eq:nodes} we bound
each $|D_j|^{-1}$ separately and minimize the sum of squares of the
nodes. For $k\ge3$ the same grid after scaling gives an upper
bound. Its optimality depends on parity.

\subsection{Certifying a minimum}

For strictly decreasing $x$ and real multipliers $\mu_i$ write
\[
 s_i(x,\mu)=\sum_{j\ne i}\frac{\mu_i+\mu_j}{x_i-x_j}.
\]
\begin{lemma}\label{lem:slope}
Suppose $y$ is feasible and there exist $\mu_i\ge0$ and $\rho>0$
with $\mu_i\log|D_i(y)|=0$ and $s_i(y,\mu)=\rho y_i$ for all $i$.
Then $y=y^*$.
\end{lemma}
\begin{proof}
For any feasible $z$ put $v=z-y$. Apply $\log t\le t-1$ to
$t=(z_i-z_j)/(y_i-y_j)>0$. Then
\[
 \begin{aligned}
 0&\le\sum_i\mu_i(\log|D_i(z)|-\log|D_i(y)|)\\
 &\le\sum_i\mu_i\sum_{j\ne i}\frac{v_i-v_j}{y_i-y_j}
 =\sum_i s_i(y,\mu)v_i=\rho\, y\cdot v .
 \end{aligned}
\]
Expanding $\norm{y+v}^2$ gives $\norm{z}^2\ge\norm{y}^2$.
Use Lemma~\ref{lem:nodes}.
\end{proof}

For both odd and even $k$ we use the same interpolation
identity to compute all the $s_i$ at once.
Write $k=n+1$, and let $H$ be a nonzero scalar multiple of
$\prod_{j=0}^n(X-x_j)$. The polynomial $B$ of degree at most $n$
with $B(x_i)=\mu_i H'(x_i)$ satisfies
\[
 B(X)=\sum_j\mu_j\frac{H(X)}{X-x_j},\qquad
 B'(x_i)=H'(x_i)s_i(x,\mu).
\]
The first equality is interpolation. In the derivative at $x_i$
the terms with $j\ne i$ give $\mu_j H'(x_i)/(x_i-x_j)$.
Differentiating the product with $X-x_i$ removed gives the remaining
contribution $\mu_i H'(x_i)\sum_{j\ne i}(x_i-x_j)^{-1}$.

\subsection{A polynomial for the multipliers}

\begin{theorem}\label{thm:odd}
For $n\ge2$ set $x_i=\cos(i\pi/n)$, $0\le i\le n$, and
$\sigma_n=(2^{n-1}/n)^{1/n}$. The nodes $\sigma_n x$ are feasible for $k=n+1$,
with
\[
 D_i(\sigma_n x)=(-1)^i
 \begin{cases}
 2&i=0,n,\\
 1&0<i<n.
 \end{cases}
\]
For odd $k$ (even $n$), $y^*=\sigma_n x$ and $V_{n+1}=\tfrac{n+2}{2}\sigma_n^2$.
The reciprocal derivative magnitudes at $y^*$ in this case are
$1/2$ at the two endpoints and $1$ at each interior node.
\end{theorem}

\begin{proof}
The nodes $x_i$ decrease strictly and sum to zero by reflection.
The double-angle formula and $\sum_{i=0}^{n-1}\cos(2i\pi/n)=0$
give $\sum_i x_i^2=(n+2)/2$. Write $T=T_n$, $U=U_{n-1}$ for
the Chebyshev polynomials given by $T_r(\cos\theta)=\cos(r\theta)$,
$U_{r-1}(\cos\theta)\sin\theta=\sin(r\theta)$. We use the identities
\[
 H=(X^2-1)U=2^{n-1}\prod_{i=0}^n(X-x_i),\qquad
 nT=XU+(X^2-1)U',\qquad H'=nT+XU .
\]
The factorization follows from the roots of $U$ and its leading
coefficient $2^{n-1}$. The middle identity is the standard Chebyshev
derivative relation. The product rule gives the last equality. At interior nodes $U(x_i)=0$,
and at the endpoints $x_i U(x_i)=nT(x_i)$. Since
$T(x_i)=(-1)^i$, the equality $D_i(\sigma_n x)=\sigma_n^n H'(x_i)/2^{n-1}$
gives the stated products and hence feasibility.

Take $n$ even. The case $n=2$ follows from the sum of squares
$2=V_3$ in Proposition~\ref{prop:small}. For $n>2$ set
\[
 \mu_i=1-x_i^2-\frac{2}{n^2}\big(1-(-1)^i\big).
\]
Both endpoint multipliers vanish. At interior nodes
$\sin(i\pi/n)\ge2/n$ by reflection and the chord bound on
$[0,\pi/2]$. Thus $\mu_i\ge0$ and $|D_i(\sigma_n x)|=1$ wherever
$\mu_i>0$.

The required interpolating polynomial is
\[
 \begin{aligned}
 B&=n\big[(1-X^2)T+XH\big]+\frac2n(1-T)\\
  &=n(X^2-1)U_{n-2}+\frac2n(1-T).
 \end{aligned}
\]
The second expression uses $T=XU-U_{n-2}$ and shows $\deg B\le n$.
In the first expression, substitution of $H(x_i)=0$ and
$T(x_i)=(-1)^i$ gives $B(x_i)=\mu_i H'(x_i)$, including zero
at both ends. Differentiate the first expression using $T'=nU$
and $H'=nT+XU$. Evaluating at $x_i$ removes the term $nH$ and gives
\[
 B'(x_i)-(n-2)x_i H'(x_i)=(2-n^2)(x_i^2-1)U(x_i)=0 .
\]
Thus $s_i(x,\mu)=(n-2)x_i$ and
$s_i(\sigma_n x,\mu)=(n-2)(\sigma_n x_i)/\sigma_n^2$. Lemma~\ref{lem:slope}
applies with $\rho=(n-2)/\sigma_n^2>0$. The sum of squares gives $V_{n+1}$
and the products give the reciprocal derivative magnitudes.
\end{proof}

What if $k\ge4$ is even, so $n$ is odd? The factor $1-(-1)^i$ now survives at the
endpoint $x_n=-1$, so the proposed multiplier fails to vanish there.
In fact the grid loses optimality.

\begin{corollary}\label{cor:cheb}
For every $n=k-1\ge1$,
\[
 V_{n+1}\le\frac{n+2}{2}\left(\frac{2^{n-1}}n\right)^{2/n},
\]
with equality exactly for odd $k$.
\end{corollary}
\begin{proof}
For $n=1$, compare $V_2=1/2$ with $3/2$. For $n\ge2$ the right
side is the sum of squares of the feasible Chebyshev grid of
Theorem~\ref{thm:odd}, optimal for odd $k$. For even $k\ge4$ the
Jacobi construction below gives an optimizer with endpoint
weight magnitudes strictly below $1/2$. The grid has endpoint values
$1/2$, so uniqueness implies strict inequality. We prove
Theorem~\ref{thm:even} independently of this comparison.
\end{proof}

Figure~\ref{fig:nodes} compares weight magnitudes for two
successive degrees. The four-node example in
Proposition~\ref{prop:small} already displays the change at the
endpoints. At $k=2$ both $|D_j(y^*)|$ are one.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[chart]
 \foreach \u/\title in {0/{odd $k=5$},7.35/{even $k=4$}}{
  \begin{scope}[xshift=\u cm]
   \draw[black!70] (-2.95,0)--(2.95,0);
   \draw[dashed] (-2.95,1.22)--(2.95,1.22);
   \draw[dotted] (-2.95,2.44)--(2.95,2.44);
   \node[mute] at (0,3.02) {\title};
  \end{scope}
 }
 \node at (3.675,1.22) {$1/2$};
 \node at (3.675,2.44) {$1$};
 \foreach \j in {0,...,4}{
    \pgfmathsetmacro{\x}{2.65*cos(45*\j)}
    \pgfmathsetmacro{\h}{(\j==0 || \j==4) ? 1.22 : 2.44}
    \draw[line width=1pt] (\x,0)--(\x,\h);
    \fill (\x,\h) circle[radius=2.5pt];
    \draw (\x,0)--(\x,-.07) node[below] {$y^*_{\j}$};
 }
 \foreach \j/\w in {0/1,1/{1/sqrt(5)},2/{-1/sqrt(5)},3/-1}{
    \pgfmathsetmacro{\x}{7.35+2.65*(\w)}
    \pgfmathsetmacro{\h}{(\j==0 || \j==3) ? 2.44/sqrt(5) : 2.44}
    \draw[line width=1pt] (\x,0)--(\x,\h);
    \fill (\x,\h) circle[radius=2.5pt];
    \draw (\x,0)--(\x,-.07) node[below] {$y^*_{\j}$};
 }
 \node at (0,-.96) {endpoint ratio $1/2$};
 \node at (7.35,-.96) {endpoint ratio $1/\sqrt5$};
\end{tikzpicture}
\caption{The heights are $1/|D_j(y^*)|$ at the minimizing nodes
in~\eqref{eq:nodes}. The interior derivative magnitudes are one,
so either endpoint height is the ratio of the interior to the
endpoint derivative magnitude. Dashed and dotted lines mark $1/2$ and $1$.
The optimal nodes run from right to left in increasing index order.
Each panel scales the horizontal axis by its own outermost node.}
\label{fig:nodes}
\end{figure}

\section{An even number of nodes}\label{sec:even}

Put $k=2m+2$, $m\ge1$, so $n=k-1=2m+1$.
We seek $2m$ interior roots with equal derivative magnitudes and
alternating signs. A product of two reflected factors lets us assign
one sign to the zeros of each factor. The Wronskian below controls
both signs at once, leaving a parameter free to make the two
endpoint multipliers vanish.

Write $p=X^2-1$ and $L=m(m+1)$. For $0\le a\le1/2$ let $f_a$ be
the monic Jacobi polynomial of degree $m$ with parameters $(-a,a)$.
In the convention of \cite[Table~18.8.1, row~1]{dlmf}, this means
the monic solution of
\begin{equation}\label{eq:jacobi}
 (p f_a')'=2a f_a'+L f_a .
\end{equation}
Define
\[
 g_a(X)=(-1)^m f_a(-X),\qquad F_a=f_a g_a,\qquad
 H_a=pF_a,\qquad I_a(x)=\int_x^1 H_a(t)\,dt .
\]
Thus $H_a$ is even and monic of degree $n+1$.

\begin{theorem}[Jacobi nodes]\label{thm:even}
There is a unique $a=a_n\in(0,1/2)$ satisfying
\[
 I_a(-1)=\int_{-1}^{1}H_a(t)\,dt=0.
\]
For this $a$, $H_a$ has $n+1$ distinct roots
$1=x_0>x_1>\cdots>x_n=-1$. With $b=(2aF_a(1))^{-1/n}>0$,
\[
 y_i^*=b x_i,\qquad
 V_{n+1}=b^2\left(\frac{n+2}{2}-\frac{1-4a^2}{2(n-2)}\right),
 \qquad
 \frac{1}{|D_i(y^*)|}=
 \begin{cases}
 a & i=0,n,\\
 1 & 0<i<n .
 \end{cases}
\]
\end{theorem}

For comparison, Wang, Huybrechs and Vandewalle
\cite[Corollary~3.8]{whv} give barycentric weights for
Gauss--Jacobi--Lobatto grids, whose interior nodes come from a
single Jacobi polynomial. Here the interior polynomial is a product.
The proof of Theorem~\ref{thm:even} occupies this section and Section~\ref{sec:balance}.

\subsection{Two identities for the product}

If $f_a=\sum_{j=0}^m h_jX^j$, equating coefficients in
\eqref{eq:jacobi} with $h_m=1$, $h_{m+1}=0$ gives
\[
 (L-j(j+1))h_j=-(j+1)\big((j+2)h_{j+2}+2a h_{j+1}\big),
 \qquad 0\le j<m.
\]
This determines $f_a$ uniquely and its coefficients are polynomial
in $a$. Reflection gives the equation for $g_a$ with $a$ replaced
by $-a$. Suppress subscripts and put $W=f'g-fg'$. Subtraction
gives $(pW)'=2aF'$, so evaluation at $1$ yields
\begin{equation}\label{eq:wronskian}
 pW=2a(F-F(1)).
\end{equation}
At a simple interior zero of $H$, the product rule gives
$H'=pW=-2aF(1)$ if $f$ vanishes and $H'=-pW=2aF(1)$ if $g$
vanishes. We still have to prove that the desired roots exist
and are simple.

For $R=(pf')(pg')$ the same equations give
\[
 R'=LpF',\qquad p(pF')'=2apW+2LpF+2R.
\]
Differentiating the second identity yields
$[p(pF')']'=4a^2F'+4L(XF+pF')$.
Thus if $u=1-4a^2$, the polynomial $F$ satisfies $\mathcal L F=0$ for
\[
 \mathcal L P=(n^2-1)(XP+pP')+(1-u)P'-[p(pP')']'.
\]
A nonzero polynomial of degree $r<2m$ cannot solve this equation.
In $\mathcal L P$ its leading coefficient is multiplied by
$(r+1)(2m-r)(2m+r+2)$ at $X^{r+1}$.

\subsection{A triangular expansion}

The operator $\mathcal L$ allows us to compare $F_a$ pointwise
for different $a$. Sums over frequencies $j,\ell$ use only
$1,3,\ldots,n$. Starting with $c_n=1$, compute in
descending order
\begin{equation}\label{eq:jacrec}
 j c_j(u)=u\sum_{\ell>j}
       \frac{\ell^2-j^2}{n^2-j^2}\,c_\ell(u),\qquad j<n .
\end{equation}
In particular $c_{n-2}=u/(n-2)$. We claim
\begin{equation}\label{eq:chebexp}
 2^{n-1} F_a=\sum_j c_j(u) U_{j-1},\qquad
 2^{n-1} F_a(1)=\sum_j j c_j(u).
\end{equation}

Indeed, for $U=U_{j-1}$ we have $XU+pU'=jT_j$ and $T_j'=jU$,
so $(pU')'=(j^2-1)U-XU'$. Multiplying by $p$, differentiating
and substituting for $(pU')'$ gives
\[
 \mathcal L U_{j-1}=(n^2-j^2)jT_j-uU'_{j-1}.
\]
The last term uses only lower frequencies, since
\[
 U'_{\ell-1}=\sum_{j<\ell}(\ell^2-j^2)T_j .
\]
To verify this, start at $\ell=1$ and differentiate
$U_{\ell+1}-U_{\ell-1}=2T_{\ell+1}$. The derivative of the right
side is $2(\ell+1)U_\ell=4(\ell+1)\sum_{j\le\ell}T_j$, by
telescoping the same Chebyshev recurrence. This gives the induction
step since $(\ell+2)^2-\ell^2=4(\ell+1)$.

In $\mathcal L(\sum_j c_j U_{j-1})$ each $T_j$ term now cancels
by \eqref{eq:jacrec}. The leading term of the sum is
$2^{n-1}X^{n-1}$, so its difference from $2^{n-1}F_a$ solves
the equation in degree below $2m$ and vanishes. Evaluation at
$1$ proves the second equality in \eqref{eq:chebexp}.
The recurrence gives polynomials $c_j$ in $u$ with nonnegative
coefficients, strictly positive in value for $u>0$.
Thus $F_a(1)>0$ throughout and $2^{n-1}F_{1/2}=U_{n-1}$.

\subsection{Pointwise comparison}

For $0\le u_1<u_2\le1$ put $d_j=c_j(u_2)-c_j(u_1)$. In the
difference of the recurrences each
$u_2c_\ell(u_2)-u_1c_\ell(u_1)$ is nonnegative, strictly so at
$\ell=n$. Hence $d_j>0$ for $j<n$. For fixed $\ell$ the multiplier
$(\ell^2-j^2)/(n^2-j^2)$ is nonincreasing as $j$ increases to
$\ell$, with terms omitted once $j\ge\ell$. Thus $j d_j$ is
nonincreasing for $j<n$, so the $d_j$ decrease strictly to $d_n=0$.

Individual $U_{j-1}$ can change sign. Their partial sums
$S_r=\sum_{i=0}^{r-1}U_{2i}$ are nonnegative on $(-1,1)$.
Indeed $2(1-X^2)S_r=1-T_{2r}$ by telescoping the Chebyshev
identities. Hence
\[
 \sum_j d_j U_{j-1}(x)
 =\sum_{r=1}^{m}(d_{2r-1}-d_{2r+1})S_r(x)>0\qquad(-1<x<1),
\]
since $S_1=1$. Increasing $a$ decreases $u$, and $p(x)<0$
in the interior. We conclude that for $0\le a<a'\le1/2$,
\begin{equation}\label{eq:jacorder}
 F_a(x)>F_{a'}(x),\qquad H_a(x)<H_{a'}(x)
 \qquad(-1<x<1).
\end{equation}

\section{From a zero integral to optimal nodes}\label{sec:balance}

The total integral $I_a(-1)$ is continuous in $a$ and strictly
increasing by \eqref{eq:jacorder}. At $a=0$ the two Jacobi factors
coincide by uniqueness, so $H_0=p f_0^2$ has negative integral.
To find the sign at $a=1/2$ we compute the entire primitive.
Its values at the Chebyshev extrema will also locate the roots
for the parameter at which the integral vanishes.

\subsection{Testing at Chebyshev extrema}

For each odd frequency $j$ put
\begin{equation}\label{eq:primitive}
 P_j=\frac{j}{j^2-4}
 \left[(1-X^2)T_j+\frac{2}{j^2}(1-T_j)
       +\frac2j Xp U_{j-1}\right].
\end{equation}
Differentiating with $T_j'=jU_{j-1}$ and
$XU_{j-1}+pU'_{j-1}=jT_j$ gives $P_j'=-pU_{j-1}$.
Also $P_j(1)=0$ and $P_j(-1)=4/[j(j^2-4)]$.
Thus $I_a=2^{1-n}\sum_j c_j(u)P_j$ by \eqref{eq:chebexp}.

At $a=1/2$ only the term $2^{1-n}P_n$ remains. Put $z_i=\cos(i\pi/n)$
and $C_n=2^{1-n}n/(n^2-4)>0$. Since $pU_{n-1}$ vanishes at $z_i$,
\[
 I_{1/2}(z_i)=C_n\left((1-z_i^2)(-1)^i+
                      \frac2{n^2}(1-(-1)^i)\right).
\]
In particular $I_{1/2}(-1)=4C_n/n^2>0$. This proves existence
and uniqueness of $a_n$. For the rest of this section use
$a=a_n$ and drop the subscript on $I,H,F$.

The difference $H_{1/2}-H$ is nonnegative, with integral
$4C_n/n^2$. Hence
\[
 I_{1/2}(x)-4C_n/n^2\le I(x)\le I_{1/2}(x)\qquad(-1\le x\le1).
\]
For $0<i<n$, reflection and the strict chord inequality on
$[0,\pi/2]$ give
$\sin(i\pi/n)\ge\sin(\pi/n)>2/n$.
Thus $1-z_i^2>4/n^2$. Using the lower bound for even $i$
and the upper bound for odd $i$ yields
\begin{equation}\label{eq:jacsign}
 (-1)^i I(z_i)>0\qquad(0<i<n).
\end{equation}

\subsection{Transferring signs to the roots}

Set $r_0=1$, $r_{n-1}=-1$. Choose one zero
$r_i\in(z_{i+1},z_i)$ of $I$ for each $1\le i<n-1$
by \eqref{eq:jacsign}. On $[r_i,r_{i-1}]$, $1\le i<n$,
maximize $(-1)^i I$. Its value at $z_i$ is positive and both
endpoint values are zero. A maximizer $x_i$ lies in the interior,
so $H(x_i)=-I'(x_i)=0$ and $(-1)^i I(x_i)>0$.
Figure~\ref{fig:alternation} tracks each sign through this step.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[chart]
 \foreach \x/\lab in {0/{r_0=1},2.6/{r_1},5.2/{r_2},7.8/{r_3},10.4/{r_4=-1}}{
    \node at (\x,1.2) {$\lab$};
    \draw[dashed,black!65] (\x,.92)--(\x,-2.45);
 }
 \node[mute,anchor=east] at (-.85,1.2) {zeros of $I$};
 \foreach \x in {1.3,3.9,6.5,9.1}
    \node at (\x,1.2) {$>$};
 \node[mute,anchor=east] at (-.3,.43) {test};
 \node[mute,anchor=east] at (-.3,-.83) {extremum};
 \node[mute,anchor=east] at (-.3,-1.78) {derivative};
 \foreach \x/\i/\sg in {1.3/1/<,3.9/2/>,6.5/3/<,9.1/4/>}{
   \node[plate,minimum width=22mm] (a\i) at (\x,.43) {$I(z_{\i})\sg 0$};
   \node[block,minimum width=22mm] (b\i) at (\x,-.83) {$I(x_{\i})\sg 0$};
   \node at (\x,-1.78) {$H'(x_{\i})\sg 0$};
   \draw[flowarrow] (a\i)--(b\i);
   \draw[black!60] (\x-1,-2.23)--(\x+1,-2.23);
   \node at (\x,-2.64) {$\mu_{\i}>0$};
 }
\end{tikzpicture}
\caption{Sign transfer for $k=6$. From left to right the zeros
run from $1$ to $-1$. Dashed lines separate the intervals of maximization.
An arrow transfers the sign from the test value to an extremum in
the same interval. Each column groups points by interval.
Matching signs of $I$ and $H'$ make the interior
multipliers in \eqref{eq:jacmu} positive.}
\label{fig:alternation}
\end{figure}

Adjoin $x_0=1$ and $x_n=-1$. The $n+1$ roots are strictly
decreasing and exhaust the degree of $H$. Thus
$H=\prod_i(X-x_i)$. Evenness gives $\sum_i x_i=0$ by comparing
the coefficient of $X^n$.

\subsection{A certificate from the primitive}

At either endpoint $|H'|=2F(1)$. At an interior root exactly one
of $f,g$ vanishes by simplicity. The product rule gives $H'=pW$
if $f$ vanishes and $H'=-pW$ if $g$ vanishes. By
\eqref{eq:wronskian}, $|H'|=2aF(1)$ at every interior root.
Scaling by $b$ as in Theorem~\ref{thm:even} gives
$D_i(bx)=b^nH'(x_i)$. Hence $bx$ is feasible, with the claimed
weight magnitudes.

The integral condition now serves a second purpose. Set
\begin{equation}\label{eq:jacmu}
 B=XH+(n+2)I,\qquad
 \mu_i=\frac{B(x_i)}{H'(x_i)}
      =\frac{(n+2)I(x_i)}{H'(x_i)} .
\end{equation}
Both endpoint multipliers vanish. For $0<i<n$, the preceding
construction gives $(-1)^i I(x_i)>0$, and exactly $i$ factors of
$H'(x_i)$ are negative. Thus $\mu_i>0$.
Since $I'=-H$, we have $B'=XH'-(n+1)H$. The leading terms cancel in $B'$
and the coefficient of $X^n$ vanishes by centering. Thus
$\deg B\le n$. The interpolation identity in Section~\ref{sec:odd}
gives $s_i(x,\mu)=B'(x_i)/H'(x_i)=x_i$. Consequently
$s_i(bx,\mu)=b^{-2}(bx_i)$, and Lemma~\ref{lem:slope} proves
optimality.

\smallhead{Reading the value from the differential equation}
Use $2m=n-1$ and $q=[X^{2m-2}]F$. To find $q$, compare
$X^{2m-1}$ in $[p(pF')']'=4a^2F'+2m(2m+2)(XF+pF')$.
Using $[X^{j+1}](pP')=j[X^j]P-(j+2)[X^{j+2}]P$ and dividing
by $2m$ gives
\[
 (2m-1)((2m-2)q-2m)-2m(2m+1)
 =4a^2+(2m+2)((2m-1)q-2m).
\]
Thus $4q=(1-4a^2)/(2m-1)-(2m-1)$. Since the roots sum to zero,
expanding the product for $H$ gives
\begin{equation}\label{eq:jacvalue}
 \sum_i x_i^2=-2[X^{n-1}]H=2-2q
 =\frac{n+2}{2}-\frac{1-4a^2}{2(n-2)} .
\end{equation}
Multiplication by $b^2$ completes Theorem~\ref{thm:even}.

\section{Computing the endpoint ratios}\label{sec:values}

For even $k\ge4$ set $n=k-1=2m+1$. The value $V_{n+1}$ and the
endpoint ratio $a_n$ can be found without computing any interior roots.

\subsection{One equation in one parameter}

By \eqref{eq:primitive} and \eqref{eq:chebexp}, the balance and
scale equations at $a=a_n$, $u=1-4a^2$, are
\begin{equation}\label{eq:scalar}
 \sum_j\frac{c_j(u)}{j(j^2-4)}=0,\qquad
 b^n=\frac{2^{n-1}}{2a\sum_j j c_j(u)} .
\end{equation}
Both sums run over $j=1,3,\ldots,n$ as in \eqref{eq:jacrec}.
The first sum is $2^{n-1}I_a(-1)/4$, strictly increasing in $a$
on $[0,1/2]$. Thus one can bracket its root by signs alone,
computing the coefficients with \eqref{eq:jacrec}.
At $k=4$ the integral is $4(5a^2-1)/15$, giving
$a_3=1/\sqrt5$ and $b=\sqrt5/2$.
At $k=6$ it is $-4(35a^4-91a^2+20)/945$, giving
$a_5^2=(91-3\sqrt{609})/70$.

\begin{table}[!ht]
\centering
\caption{Even degrees $k=n+1$. The three decimal columns
are rounded to the places shown. The last column specifies a
rational lower endpoint $\ell$ with $\ell<a_n<\ell+10^{-13}$.}
\label{tbl:even}
\smallskip
\begin{tabular*}{.92\linewidth}{@{\extracolsep{\fill}}rrrrr@{}}
\toprule
$k$ & $a_n$ & $V_k$ & $n^3(1/2-a_n)$ & $10^{13}\ell$\\
\midrule
4  & 0.4472135955 &  3.00000000 & 1.425233 & 4472135954999\\
6  & 0.4923155771 &  5.57284767 & 0.960553 & 4923155771378\\
8  & 0.4974309195 &  8.46843784 & 0.881195 & 4974309194940\\
10 & 0.4988312258 & 11.57370968 & 0.852036 & 4988312258053\\
20 & 0.4998805093 & 28.63889631 & 0.819587 & 4998805092921\\
\bottomrule
\end{tabular*}
\end{table}

For each row of Table~\ref{tbl:even} the first sum in
\eqref{eq:scalar} has opposite signs at $\ell$ and $r=\ell+10^{-13}$.
To check the rounding of $V_k$, set
\[
 S(t)=\sum_j j c_j(1-4t^2),\qquad
 Q(t)=\frac{n+2}{2}-\frac{1-4t^2}{2(n-2)} .
\]
On $[\ell,r]$ both are positive, $S$ is nonincreasing by
\eqref{eq:jacrec} and $Q$ is nondecreasing. Hence
\[
 \left(\frac{2^{n-1}}{2r S(\ell)}\right)^2 Q(\ell)^n
 \le V_k^n\le
 \left(\frac{2^{n-1}}{2\ell S(r)}\right)^2 Q(r)^n .
\]
Comparing these bounds with the $n$th powers of the rounding
endpoints uses only rational arithmetic. For $k=4$ one may use
$V_4=3$ directly.

\subsection{Approach to one half}

\begin{theorem}\label{thm:endpoint}
As $k\to\infty$ through even integers, with $n=k-1$,
\[
 n^3(1-4a_n^2)\longrightarrow\frac{32}{\pi^2},
 \qquad n^3(1/2-a_n)\longrightarrow\frac8{\pi^2}.
\]
\end{theorem}

\begin{proof}
Put $u=1-4a_n^2$, $A_j=j c_j(u)$,
$w_j=1/[j^2(j^2-4)]$, $W_n=\sum_{j<n}w_j$ and $q_n=1/[n(n^2-4)]$.
Here and below indices are positive odd integers. Since
$4w_j=1/(j^2-4)-1/j^2$, telescoping gives
\[
 4W_n=-\frac14\left(\frac1{n-2}+\frac1n\right)
        -\sum_{j<n}\frac1{j^2}.
\]
Thus $W_n\le-1/4$ and $W_n\to-\pi^2/32$ by removing the even terms
from $\sum_{r\ge1}1/r^2=\pi^2/6$, where $r$ runs over all integers
starting at one.

For $j<n$, the term $\ell=n$ in \eqref{eq:jacrec} and
the comparison with $u_1=0$, $u_2=u$ in Section~\ref{sec:even}
give $u\le A_j\le A_1$. Isolating $j=n$ in \eqref{eq:scalar}
gives $\sum_{j<n}A_jw_j=-q_n$. Only $w_1=-1/3$ is negative, so
\[
 uW_n-\frac{A_1-u}{3}\le -q_n\le A_1 W_n\le uW_n .
\]
In particular $A_1\le4q_n$. On the other hand, in the recurrence
for $A_1$ the multipliers are at most one and $c_\ell\le A_1$
for $\ell<n$, so $A_1\le u(1+mA_1)$. Combining the bounds gives
\begin{equation}\label{eq:jacbound}
 -W_n\le\frac{q_n}{u}\le -W_n+\frac{4m q_n}{3}.
\end{equation}
Now $n^3q_n\to1$ and $m q_n\to0$, so $q_n/u\to\pi^2/32$ and
$n^3u\to32/\pi^2$. Hence $a_n\to1/2$. The identity
$1/2-a_n=u/[2(1+2a_n)]$ proves the second limit.
\end{proof}

\smallhead{Formalization and assistance}
The distribution at
\href{https://github.com/ixixi/flattening-border-rank/tree/v1.2.1}{%
\texttt{ixixi/flattening-border-rank}, tag \texttt{v1.2.1}},
contains this paper, the matching statement index
\texttt{FORMALIZATION.md} and checks in \texttt{checks/Verify.lean}.
The \href{https://github.com/ixixi/flattening-border-rank/tree/827d6e6cb16712d6fda4d5f9957e68de27e23f2f/FlatteningBorderRank}{%
Lean source at commit \texttt{827d6e6cb167}} covers the statements above.

AI systems contributed to proofs, literature searches, formalization,
writing, diagrams and typesetting. AI-generated notes suggested the Chebyshev and
Jacobi constructions and the endpoint asymptotic. AI feedback suggested
the formulation in terms of a monic polynomial on the unit sphere
of root tuples.

\end{document}